\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,mathtools,microtype}
\usepackage[unicode,hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\R}{\mathbb R}

\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\spann}{span}
\allowdisplaybreaks[2]
\author{Eren Ercan}
\thanks{\textit{Email address:} \texttt{eren321@gmail.com}}
\date{}
\title[Recovery of regularization paths]{Minimax recovery of regularization paths from noisy gradients and function values}
\hypersetup{pdftitle={Minimax recovery of regularization paths from noisy gradients and function values},pdfauthor={Eren Ercan}}
\theoremstyle{definition}
\newtheorem*{slateconjecture}{Conjecture}
\newtheorem{slatequestion}{Question}
\begin{document}
\begin{abstract}
We compute the smallest simultaneous prediction radius for the minimizers of a smooth strongly convex function under changes in the linear load and the quadratic penalty. A semidefinite program using local Gram matrices accepts noisy gradients, intervals of function values and any finite list of ridge parameters, including negative penalties above the loss of strong convexity. For a sum of squared errors one unused dimension suffices, regardless of the number of observations or targets. Two compatible functions realize the diameter along a single line. We also treat general quadratic loss by a semidefinite program and give a discretization bound for integrated error along a continuous path.
\end{abstract}
\maketitle
\enlargethispage{4pt}

\section{A simultaneous prediction problem}

Let $0<\mu<L$. A function $f:\R^d\to\R$ is $\mu$-strongly convex and has $L$-Lipschitz gradient. We have a nonempty consistent list of observations $\nabla f(x_i)=g_i$ for $1\le i\le n$. They can have been obtained adaptively. For $n<j\le n+k$, prescribe arbitrary vectors $g_j$ and ask for
\[
 x_j=\arg\min_x\{f(x)-g_j^t x\}.
\]
A single unknown function must explain all answers. A typical example is perturbing linear load terms after a costly optimization run. Write $Z$ for the matrix of these last $k$ columns. For a positive definite $k$ by $k$ matrix $W$ use the norm
$\|Z\|_W^2=\tr(W Z^t Z)$. The target is the smallest ball containing all possible $Z$ in this norm.

The interpolation inequalities of Taylor, Hendrickx and Glineur \cite{THG} characterize the feasible data. Geometric descent \cite{BLS} uses enclosing balls for a single optimum. In the present problem, the observations are fixed in the observed coordinates and predictions at different loads have to be coupled. Convex optimization computes the radius even when the number of loads greatly exceeds the unused dimension.

Translate all points by $-x_1$ and all gradients by $-g_1$, which corresponds to translating the argument and subtracting a linear form. At the end undo the point translation. Put
\[
 S=\spann\{x_1,\ldots,x_n,g_1,\ldots,g_{n+k}\},
 \quad \alpha=1/L,\quad b=1/\mu-1/L.
\]
For observed indices set $u_i=x_i-\alpha g_i$. At each target use a variable $u_j\in S$. Write $U$ for the matrix of the target $u_j$ and $G$ for the target gradients. Introduce $M=M^t\in\R^{k\times k}$ and numbers $h_i$ at all indices. Put $e_i=0$ for observations and $e_{n+j}$ equal to the $j$th coordinate vector. Define $u_i^0=u_i-Ue_i$ and
\[
 D_{ij}=\|u_i^0-u_j^0\|^2+
 2\langle u_i^0-u_j^0,U(e_i-e_j)\rangle+
 (e_i-e_j)^tM(e_i-e_j).
\]
Here $u_i^0$ is fixed even at targets, where it is zero. Use the constraints
\begin{align}
 &M\succeq U^tU,\qquad h_1=0,\label{eq:gram}\\
 &h_j-h_i\ge \langle u_i,g_j-g_i\rangle+D_{ij}/(2b)
               \qquad(1\le i,j\le n+k).\label{eq:edges}
\end{align}

\begin{theorem}\label{thm:center}
Suppose either $\dim S^\perp\ge k$, or $\dim S^\perp\ge1$ and every entry of $W$ is nonnegative. Then
\begin{equation}\label{eq:opt}
 \min_C\sup_f\|Z-C\|_W^2=
 \max_{\eqref{eq:gram},\eqref{eq:edges}}\tr[W(M-U^tU)].
\end{equation}
Every maximizer gives the same center $C=U+\alpha G$.
Two possible response matrices have midpoint $C$ and distance twice the radius. In the nonnegative case all their column differences can be chosen on a single line. Without either dimension hypothesis the program still gives an enclosing ball.
\end{theorem}

The first constraint and the hypograph of the objective are Schur complements. Thus \eqref{eq:opt} is a semidefinite program with no matrices indexed by the ambient coordinates outside $S$. For diagonal $W$ it reduces further to a second-order cone program.

\section{Interpolation and reflection}

\begin{lemma}\label{lem:interpolation}
A list of pairs $(g_i,x_i)$ is feasible precisely when numbers $h_i$ exist such that
\begin{equation}\label{eq:smooth}
 h_j-h_i\ge (x_i-\alpha g_i)^t(g_j-g_i)
     +\frac{\|(x_j-\alpha g_j)-(x_i-\alpha g_i)\|^2}{2b}.
\end{equation}
\end{lemma}
\begin{proof}
By smoothness and strong convexity duality,
$H=f^*-\alpha\|\cdot\|^2/2$ is convex and $b$-smooth.
Conversely each such $H$ gives an admissible $f$ by conjugating back.
These duality facts follow from the correspondence between strong convexity and smoothness of the conjugate, and the characterization of $L$-smooth convex functions by convexity of $L\|\cdot\|^2/2-f$ \cite{THG}.
At the prescribed points $\nabla H(g_i)=p_i=x_i-\alpha g_i$.
Applying the descent inequality to $H-p_i^t(\cdot)$ at $g_j$ with step $1/b$ and comparing with its minimum at $g_i$ proves necessity.
Conversely define
\[
 K(p)=\max_i\{g_i^tp_i-h_i+g_i^t(p-p_i)+\|p-p_i\|^2/(2b)\}.
\]
By \eqref{eq:smooth} term $i$ is active at $p_i$. Hence $g_i\in\partial K(p_i)$, and $K^*$ is a convex $b$-smooth interpolant.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:center}]
Project each target $p_j$ onto $S$ to obtain $u_j$ and take its full Gram matrix as $M$. This gives \eqref{eq:gram}--\eqref{eq:edges}. Conversely the slack $A=M-U^tU$ specifies the Gram matrix of missing components. The feasible set is compact. Indeed adding both inequalities for any index and index one bounds the corresponding $D_{i1}$ by $b\sqrt{D_{i1}}\|g_i\|$, since $u_1=0$ and $\|u_i\|^2\le D_{i1}$. This bounds all entries of $M,U$, then the two directed inequalities bound all $h_i$.

Let $(U,M,h)$ maximize \eqref{eq:opt} with value $r^2$ and take any feasible $(U',M',h')$. Differentiating along their segment at the maximizer gives
\[
 \tr W\big(M'-U'^tU'+(U'-U)^t(U'-U)\big)\le r^2.
\]
For a true response the left side is precisely its squared distance from $U+\alpha G$.

If $\dim S^\perp\ge k$, realize $A$ by columns of $V$ in $S^\perp$. Then $C+V$ and $C-V$ are both feasible by Lemma~\ref{lem:interpolation}. If $W$ has nonnegative entries, put $s_i=\sqrt{A_{ii}}$. Replacing $A$ by $ss^t$ preserves diagonals, increases all off-diagonal entries weakly, and therefore only decreases the $D_{ij}$. It cannot decrease the objective. Thus the new point is optimal and one spare dimension suffices to realize it. The two responses force the radius $r$ and the unique center $C$ by the parallelogram identity.
\end{proof}

\begin{corollary}\label{cor:cone}
For entrywise nonnegative $W$, replace $A$ by nonnegative variables $a_i$ on the diagonal, zero at observed indices, and $z_{ij}$ off the diagonal satisfying $0\le z_{ij}\le\sqrt{a_i a_j}$, with $z_{ii}=a_i$. In \eqref{eq:edges} use
\[
 D_{ij}=\|u_i-u_j\|^2+a_i+a_j-2z_{ij}.
\]
Maximize $\sum_{i,j>n}W_{i-n,j-n}z_{ij}$. This second-order cone program has the same value and centers as \eqref{eq:opt}.
\end{corollary}
\begin{proof}
All off-diagonal $z_{ij}$ can be raised to their upper bounds. This realizes the rank-one replacement in the proof.
\end{proof}

Thus the computation also applies to a joint forecast whose errors enter a positive weighted average as well as separate squared penalties. For a single target, one can eliminate the $h_i$ by requiring the sum of the right sides around each directed cycle to be nonpositive. The longest paths between observed nodes are precomputed once, since the observed graph has no positive cycle.

\begin{example}\label{ex:spare}
The spare dimension can matter even for one target. Take $\mu=1,L=4$ and, before translation, the observations $f'(0)=-1,f'(1)=1$. The possible zeros on the line form $[1/4,3/4]$ by piecewise linear interpolation of the derivative. Embed the data along the first axis of a plane. The two pairwise conditions with target gradient zero give disks of radius $3/8$ centered at $3/8$ and $5/8$ on this axis. Their intersection has vertical radius $1/\sqrt8$ at $1/2$. Both endpoints are feasible. In \eqref{eq:smooth}, before translation, take $h$ at gradients $-1,0,1$ to be $0,3/8,1$ respectively. Hence the minimax radius has increased from $1/4$ to $1/\sqrt8$.
\end{example}

\section{Integrated error over a path}

Let $\nu$ be a probability on a compact set $T$ of load vectors, and take the translated space $S$ to include all of $T$. Use $L^2(\nu;\R^d)$ for the prediction error. Write $r$ for its minimax radius. For a measurable partition into cells of diameter at most $\eta$ choose a representative in each positive-mass cell. Take the diagonal weights equal to cell masses in \eqref{eq:opt} and write $r_\eta$ for the resulting radius.

\begin{theorem}\label{thm:continuum}
If $S^\perp$ contains a line then $|r-r_\eta|\le\eta/\mu$. The true center is the midpoint of two admissible response functions differing along a single fixed line, with $L^2$ distance $2r$.
\end{theorem}
\begin{proof}
Every response $\nabla f^*$ is $1/\mu$-Lipschitz. Replacing it on each cell by its sampled value moves it by at most $\eta/\mu$ in $L^2$. The radius of a bounded set changes by at most its Hausdorff displacement, and projecting onto the space of step functions cannot increase any sampled distance. This gives the bound.

Take meshes tending to zero and choose the two interpolants from the finite theorem with opposite deviations along a fixed unit vector in $S^\perp$. Their gradient maps agree at the first observation and have the same Lipschitz bound. On a subsequence they converge locally uniformly by compactness on balls and diagonal extraction. Normalize the dual functions at the first observation. Integration along segments gives locally uniform convergence of these functions with their gradients. Strong convexity and smoothness pass to the limit by their defining inequalities. Thus the limiting pair is admissible. Their differences lie on the fixed line on the support of $\nu$ by convergence of the step approximations in $L^2$. The midpoint of those approximations encloses the original response set to radius $r_\eta+\eta/\mu$, and their distance is $2r_\eta$. Passing to the limit proves both assertions.
\end{proof}

\section{Noisy observations and varying regularization}

Suppose a single fit must support an entire regularization path, with uncertain training gradients. A penalty can also be partially withdrawn. The new feature is that the gradients at which one must interpolate now depend on the unknown answers themselves. We work in the original coordinates, without translating the data.

At fixed points $z_i$ we know estimates $y_i$ of $\nabla f(z_i)$ with errors at most $\epsilon_i$, and optionally finite intervals containing $f(z_i)$. Assume there is at least one observation and that the data are consistent. Targets indexed by $j$ are
\[
 x_j=\arg\min_x\{f(x)+\rho_j\|x\|^2/2-v_j^tx\},\qquad \rho_j>-\mu .
\]
Let $S$ now span all $z_i,y_i,v_j$. At every node set
\[
 (c_i,\delta_i)=
 \begin{cases}
 (Lz_i,L)&\text{observation},\\
 (v_i,\rho_i)/(1+\alpha\rho_i)&\text{target}.
 \end{cases}
\]
With $p_i=x_i-\alpha g_i$ as in Lemma~\ref{lem:interpolation}, where $x_i=z_i$ at observations, both types satisfy
\[
 g_i=c_i-\delta_i p_i,\qquad
 x_i=\alpha c_i+d_i p_i,\qquad d_i=1-\alpha\delta_i.
\]
At a target $d_i>0$, and at all nodes $\delta_i+1/b>0$.

Use variables $u_i\in S$, $h_i\in\R$, $m_{ij}=m_{ji}$ with $m_{ii}=m_i$. In the constraints below square brackets mean expand, replacing $p_i$ by $u_i$ in linear terms and $p_i^tp_j$ by $m_{ij}$ in quadratic terms. Require
\begin{align*}
 [\|g_i-y_i\|^2]&\le\epsilon_i^2 \quad\text{at observations},\\
 [g_i^tz_i-h_i-\alpha\|g_i\|^2/2]&\in\text{the reported interval, when present},\\
 h_j-h_i&\ge [p_i^t(g_j-g_i)+\|p_i-p_j\|^2/(2b)]\quad\text{at all pairs}.
\end{align*}
When there are no value reports, fix $h_1=0$. All displayed constraints are affine. Add only the local Gram constraints
\begin{equation}\label{pairlift}
 \begin{pmatrix}
 m_i &m_{ij}&u_i^t\\
 m_{ij}&m_j&u_j^t\\
 u_i&u_j&I_S
 \end{pmatrix}\succeq0\qquad(i\ne j).
\end{equation}
Thus one has small semidefinite constraints, even with function values.

\begin{theorem}\label{noisy}
Suppose $S^\perp$ contains a line and $W$ is positive definite with nonnegative entries. In the lifted problem the squared minimax radius equals the maximum of
\[
 \sum_{i,j\ {\rm targets}} W_{ij}d_i d_j(m_{ij}-u_i^tu_j).
\]
The center has columns $\alpha c_i+d_i u_i$ from any optimizer. Two admissible functions with opposite deviations along the same line attain the diameter. Each Gram constraint has order $\dim S+2$, independent of the number of targets.
\end{theorem}
\begin{proof}
Project any interpolant onto $S$ to obtain the $u_i$, retaining full inner products $m_{ij}$. The interval conditions follow by conjugacy. Conversely, write $s_i=(m_i-\|u_i\|^2)^{1/2}$. The Schur complement gives $m_{ij}\le u_i^tu_j+s_i s_j$. Raising each off-diagonal entry to this bound preserves every constraint. Indeed the coefficient on the right of the directed edge $i\to j$ is $-(\delta_j+1/b)<0$. No observation condition involves such an entry. The objective can only increase. For any unit $e\in S^\perp$ both choices $p_i=u_i\pm s_i e$, with common sign, now satisfy Lemma~\ref{lem:interpolation}. Its construction gives the specified $h_i$ as well as the gradients, so the observed values are respected. At target nodes the relations for $x_i,g_i$ imply the first-order condition for the regularized minimizer.

This replacement also proves compactness. At one observation the gradient is bounded, so $\|\nabla f(0)\|$ is bounded by smoothness. Strong monotonicity gives $(\mu+\rho_j)\|x_j\|\le\|v_j\|+\|\nabla f(0)\|$. Hence all $m_i$ before replacement are bounded, then all other variables by \eqref{pairlift}, the directed edges and the normalization or value interval. The objective is concave since $\diag(d_i)W\diag(d_i)$ is positive definite on target indices. Differentiating toward the lift of a true response as in Theorem~\ref{thm:center} shows that every such response is within the stated radius of the proposed center. The two lifts force equality by reflection.
\end{proof}

The proof also allows joint constraints $\sum_i\omega_i\|g_i-y_i\|^2\le E$ with positive weights, in place of separate error bars. One application is a deterministic confidence region obtained from a joint bound on the accumulated error of a stochastic oracle.

\begin{corollary}\label{ridgepath}
Fix a probability law of $(v,\rho)$ on a compact set with $\rho\ge-\mu+\kappa$, $\kappa>0$. Suppose a unit direction is orthogonal to all loads and observed data. For any observation $i$ put
\[
 A=\|y_i\|+\epsilon_i+L\|z_i\|,\qquad D=(A+\sup\|v\|)/\kappa .
\]
For cells of diameter $\eta$ in the metric $\|v-v'\|+D|\rho-\rho'|$, the radius for integrated squared loss, taken in root mean square, differs from the finite representative radius by at most $\eta/\kappa$. A pair differing along one line again attains the diameter.
\end{corollary}
\begin{proof}
Strong monotonicity bounds all responses by $D$ and their differences for one function by $(\|v-v'\|+D|\rho-\rho'|)/\kappa$. Thus the step approximation and radius argument of Theorem~\ref{thm:continuum} applies. For compactness, gradients at zero are bounded by $A$. Values there are uniformly bounded by smoothness if any value interval was given, and may be normalized to zero otherwise. Extract locally uniform limits of the functions and gradients. The gradient and value constraints are closed, and the response maps converge uniformly by strong monotonicity on the ball of radius $D$. Passing to the limit in the reflecting pairs proves the claim.
\end{proof}

\section*{Dimension and prediction of contrasts}
The reflection in Theorem~\ref{thm:center} aligns all displacements
when the weights are nonnegative. Consider instead the variation
across loads in directions unseen by the observations. Fix $\mu=1$,
$L=2$ and the sole observation $\nabla f(0)=0$. For $k$ loads in
their span $S$, take the ambient space $S\oplus\R^m$ and write
$z_j$ for the projection of the $j$th response on $\R^m$.
With $\bar z=k^{-1}\sum_j z_j$, put
\[
 V_m=\sup_f k^{-1}\sum_{j=1}^k\|z_j-\bar z\|^2 .
\]
The centering matrix has negative off-diagonal entries. The
distance constraints in \eqref{eq:edges} suggest comparison with
maximum variance embedding (arXiv:2003.05582, Section 1.1).
Here all distances come from the loads and one convex interpolant
must realize all the displacements.

\begin{slateconjecture}
Uniformly for $k\ge3$ and $1\le m\le k$,
\[
 \sup_{\text{load lists with }V_m>0}\frac{V_k}{V_m}
 \asymp 1+\frac{\log k}{m\log\log(3k)}
\]
with absolute constants and unrestricted dimension of the load span.
\end{slateconjecture}

\begin{slatequestion}
For the full loss in \eqref{eq:opt}, allow arbitrary consistent
observations, $\dim S^\perp=1$ and $W\succ0$ of either sign off the
diagonal. Can the ratio of the right side to the left side, when
positive and finite, grow without bound as $k$ increases at
$\mu=1,L=2$? Here the predictor also pays for uncertainty inside
the observed span.
\end{slatequestion}

\begin{slatequestion}
With $\mu=1,L=2$, rational loads and the sole observation above,
is approximation of $V_1$ within some universal factor $1+c>1$
NP-hard even for loads of equal norm? The load dimension may
grow with $k$.
\end{slatequestion}

\end{document}